\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Rational points over proper algebraic extensions}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Rational Points over All Proper Algebraic Extensions of a Number Field},
  pdfkeywords={Rational points, number fields, Brauer-Manin obstruction, weak approximation}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\D}{\mathcal D}
\newcommand{\ol}{\overline}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Trd}{Trd}
\DeclareMathOperator{\Nrd}{Nrd}
\DeclareMathOperator{\im}{im}
\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Rational Points over All Proper Algebraic\\Extensions of a Number Field}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Over every number field \(k\) we construct a smooth projective geometrically unirational variety of dimension \(22\) with no \(k\)-point and with Zariski dense points over every proper algebraic extension of \(k\). It has points everywhere locally. Two Brauer classes that remain independent over the algebraic closure account for the failure of the Hasse principle. Over any proper finite extension weak approximation fails, and the minimum number of places needed to witness failure is unbounded as the extension varies.
More generally, we characterize the finite sets of exceptions to solubility among finite extensions of \(k\). They are exactly the sets closed under passage to intermediate fields up to \(k\)-isomorphism. The construction prescribes a joint Brauer evaluation image at a given finite place. We compute its change over every finite local extension and prove density in the Brauer--Manin set over every finite extension of \(k\).
\end{abstract}



\section{The exceptional fields}

In 2011 Larson \cite{Larson} asked whether a projective variety over \(\Q\) with points over every number field other than \(\Q\) must have a rational point. As Clark observed in his answer, any counterexample must satisfy two conditions. Points over quadratic and cubic fields force the index to be one. At each place one can choose a quadratic field split there, so the variety must have points everywhere locally. We construct counterexamples over every number field and describe the obstruction over every finite extension.

\begin{theorem}\label{main}
For any number field \(k\) there exists a smooth projective geometrically integral, geometrically unirational variety \(X/k\) of dimension \(22\) such that
\[
 X(k)=\varnothing,\qquad
 X(L)\ \text{is Zariski dense in }X_L
 \quad\text{for every proper algebraic extension } L/k .
\]
It has points everywhere locally. Its Brauer group modulo constants maps isomorphically onto the geometric Brauer group \(\F_2^2\). The full group gives a Brauer--Manin obstruction over \(k\), and every subgroup with proper image modulo constants leaves an adelic point.
\end{theorem}

Here a proper extension means a strict extension. The algebraicity condition in Theorem~\ref{main} is essential. A point over \(k(t)\) would specialize to a point over the infinite field \(k\). We give equations for a dense affine open over \(\Q\) in Section~\ref{small}. The dimension is an upper bound for this existence problem. Corollary~\ref{places} describes the failure of weak approximation even when points are dense in the Zariski topology.

\Needspace{8\baselineskip}
\begin{theorem}\label{finite}
Let \(\D\) be a finite set of finite extensions of a number field \(k\), taken up to \(k\)-isomorphism. The following are equivalent.
\begin{enumerate}
\item If \(K\in\D\) and \(L\) admits a \(k\)-embedding into \(K\), then \(L\in\D\).
\item Some finite-type \(k\)-scheme has no point precisely on the members of \(\D\) among the finite extensions of \(k\).
\item A smooth projective geometrically integral, geometrically unirational \(k\)-variety \(Z\) has no point on the members of \(\D\) and has Zariski dense points over all other algebraic extensions of \(k\).
\end{enumerate}
In (iii) one can require local solubility and density of rational points in the Brauer--Manin set after every finite base change.
\end{theorem}

In particular, for each finite extension \(K/k\) there are two such varieties whose solubility differs on exactly the isomorphism class of \(K\) among all algebraic extensions. Even complete knowledge of local solubility and of the indices after all finite base changes cannot replace that single observation. Section~\ref{down} proves these assertions and shows that every finite extension over which the variety has a point may be realized as the exact field of definition of a point.

\subsection{A place with prescribed evaluations}

Write \(\Br\) for the cohomological Brauer group, \(\Br_0\) for the image of the constants and \(\Br_1\) for the kernel of restriction to an algebraic closure. For a number field \(L\) we use the full adelic space \(X(\A_L)\), with the ordinary local topology also at infinity. The Brauer--Manin set \(X(\A_L)^{\Br}\) consists of the adelic points orthogonal to every class under the sum of local invariants.

Fix \(r\ge1\), write \(G=\F_2^r\), and identify \(\{0,1/2\}\subset\Q/\Z\) with \(\F_2\) by \(1/2\mapsto1\). For \(\beta_1,\ldots,\beta_r\in\Br(X)[2]\) and any finite extension \(M/k_v\) let \(e_M\) send a point to the vector of local invariants of its evaluations. For \(L/k\) finite put \(e_L^{\rm ad}=\sum_w e_{L_w}\), the sum over the places of \(L\). For \(S\subseteq G\), let \(dS\) denote all sums of exactly \(d\) elements of \(S\), allowing repetitions.

\begin{theorem}[Evaluation over extensions]\label{law}
Let \(p\) be a finite place of \(k\) and \(\varnothing\ne S\subseteq G\). There exist a smooth projective geometrically integral, geometrically unirational variety \(X/k\) and classes \(\beta_1,\ldots,\beta_r\in\Br(X)[2]\) with the following properties.
\begin{enumerate}
\item For every field extension \(K/k\), restriction induces an isomorphism
\[
  \Br(X_K)/\Br_0(X_K)\ \xrightarrow{\;\sim\;}\ \Br(X_{\ol K})\simeq G .
\]
The images of the \(\beta_i\) form a basis. In particular \(\Br_1(X_K)=\Br_0(X_K)\).
\item For every place \(v\) of \(k\) and every finite \(M/k_v\),
\begin{equation}\label{images}
 e_M(X(M))=
 \begin{cases}
 \{0\} & v\ne p,\\
 S & v=p,\ M=k_p,\\
 G & v=p,\ [M:k_p]>1 .
 \end{cases}
\end{equation}
\item For every finite extension \(L/k\), writing \(d=[L:k]\), one has
\begin{align}
 e_L^{\rm ad}(X(\A_L))&=
 \begin{cases}
 dS & p\text{ splits completely in }L,\\
 G & \text{otherwise},
 \end{cases}\label{adel}\\
 \ol{X(L)}&=X(\A_L)^{\Br}=(e_L^{\rm ad})^{-1}(0).\label{approx}
\end{align}
Whenever \(X(L)\ne\varnothing\), it is Zariski dense in \(X_L\).
\end{enumerate}
One may take dimension \(11r+(6r+5)|G\setminus S|\), or just \(11r\) if \(S=G\setminus\{0\}\).
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{main}]
Take \(r=2\) and \(S=\{(1,0),(0,1),(1,1)\}\). Over \(k\) the sum misses zero. The vectors in \(G\) record evaluations on the chosen basis. For any proper subspace of classes modulo constants there is a nonzero vector annihilating it under the coordinate pairing. This vector occurs as an adelic sum, so the subspace leaves an adelic point. Over a proper finite extension, either one local image is already \(G\), or the sum is \(dS\) with \(d\ge2\). Two equal vectors sum to zero, as do the three distinct vectors. Adding pairs covers every \(d\ge2\). Apply \eqref{approx}. Every proper algebraic extension contains a proper finite one. Density persists under further base change, as one sees on affine charts by expanding coefficients in a basis over the smaller field.
\end{proof}

\subsection{Relation to previous work}

Berg, Pagano, Poonen, Stoll, Triantafillou, Viray and Vogt \cite[Corollary~3.2 and Theorem~7.1]{Berg} realize prescribed local images for an elementary abelian \(2\)-group at places obtained in their construction. They use the complement of zero to force every generator to be needed. Liang and Liu \cite[Theorem~1.1]{LL} prescribe a finite abelian group and a subgroup precisely controlling the obstruction under a roots-of-unity hypothesis. We use the same linear algebra over \(\F_2\) as in \cite{Berg} to test which subgroups obstruct.

The behavior under extension is a separate question. For a single class of order two modulo constants, the split-place argument of Balestrieri and Newton \cite[\S8, proof of Theorem~1.6]{BN} gives persistence of an obstruction in odd degree when a suitable finite set of places splits completely. Viray \cite[\S4.3]{Viray} surveys persistence results. Roven and Wang \cite[Theorem~1.1]{RW} prove solubility over every even-degree extension for everywhere locally soluble conic bundles over the line with four geometric singular fibers. Linh \cite{Linh} constructs transcendental obstructions on homogeneous spaces. In the example over \(\Q\) of Linh and Wang \cite[Proposition~4.11 and Example~4.13]{LW}, a local degree at least two over \(2\) suffices for solubility. Their example has index one and unramified Brauer group of order two modulo constants.

For Ch\^atelet surfaces, Wu \cite[Theorem~1.1]{Wu} prescribes when weak approximation holds away from a set of places over every intermediate field of a given finite extension. Nakahara and Roven \cite[Theorem~1.2]{NR} give conditions ensuring weak approximation over all finite extensions. Here the same variety fails weak approximation over every proper finite extension. We compute how many places must be prescribed before that failure can be detected.

Our construction fixes the place in advance, gives the exact image on every finite extension of every completion, and proves \eqref{approx} for the same variety throughout. The classes survive over algebraically closed constants, whereas the conic bundles in \cite[Theorem~7.1]{Berg} split over a quadratic extension. In particular, odd-degree extensions in which \(p\) splits completely are covered by the sum formula, even though the local fields above \(p\) have not changed. Section~\ref{odd} describes which odd degrees suffice. Section~\ref{partwa} treats simultaneous approximation at subsets of places.

\hd{Method}
Sections~\ref{norms} and~\ref{eqsec} construct the equations using two quaternion algebras differing by a fixed class. A prescribed trace on one forces that algebra to split at an auxiliary place. A norm on the other controls its ramification and makes the class unramified on a compactification. A final condition detects whether a local field has enlarged its residue field or its value group. For the complement of zero we put this condition inside the same norm. Section~\ref{brsec} computes the Brauer group on the compactification. Section~\ref{local} determines the local images. The proof of approximation in Section~\ref{lift} uses reciprocity to choose global quaternion algebras before approximating any of the traces. For the point-existence criterion one needs only the extension of the displayed classes in Lemma~\ref{extend}. The computation of the entire group in Lemma~\ref{generic} and Proposition~\ref{basis} explains why no other geometric classes occur.

\section{Traces and a norm in a quaternion algebra}\label{norms}

We recall the facts about quaternion algebras used below \cite[Chapters~13--14]{Voight}. A quaternion algebra over a number field is determined by its ramification set, which can be any finite even set of noncomplex places. Its local invariant is \(1/2\) at a ramified place and zero elsewhere. Extension of local fields multiplies the invariant by the local degree. A quadratic field embeds in a quaternion algebra precisely when it splits the algebra. Over a number field this means it is a field at every ramified place. The split quadratic algebra embeds in a split quaternion algebra. Write \((A,b)\) for the quaternion algebra with anticommuting generators \(I,J\) of squares \(A,b\ne0\). For fixed \(A\), two second entries give the same class exactly when their ratio is a norm from the quadratic \'etale algebra defined by \(A\).

\subsection{A geometric form of the trace test}

Over a field \(F\) of characteristic zero let \(D\) be a quaternion algebra. Write
\[
 S_D=\{\Trd(x):x\in D,\ \Nrd(x)=1,\ \Trd(x)^2\ne4\},
 \qquad T(D)=S_D+S_D.
\]
Every test in which \(z\in T(D)\) occurs will use its own free trace \(s\), imposing \(s,z-s\in S_D\). For \(D=(A,b)\) the condition \(s\in S_D\) is given by \(s^2\ne4\) and the affine quadric
\begin{equation}\label{quad}
 A U^2+b V^2-Ab W^2=s^2-4.
\end{equation}
Indeed the norm-one element is \((s+UI+VJ+WIJ)/2\). If \(D\) is split, all \(s\ne\pm2\) occur by companion matrices. In a division algebra they occur exactly when \(Z^2-sZ+1\) generates an embedded quadratic field.

The trace method for defining semilocal rings was developed by Poonen and Koenigsmann \cite{Poonen,Koen}. We give the special case of Daans \cite[Theorem~5.1]{Daans} needed here, specifying open conditions on the traces for use in approximation.

\begin{lemma}\label{trace}
For a nonarchimedean local field \(F\) of characteristic zero and a division quaternion algebra \(D/F\), one has \(T(D)=\OO_F\). For each integral target, the admissible first traces contain a nonempty open set. If \(F\) is a number field and \(D\) is split at every real place, then \(T(D)\) is the intersection of the valuation rings at its finite ramified places, with empty intersection interpreted as \(F\).
\end{lemma}
\begin{proof}
An element of norm one in a local division algebra has integral trace. Conversely, at a finite ramified place every separable irreducible quadratic polynomial \(Z^2-sZ+1\) gives an admissible trace. In the residue field of order \(h\) call the residues giving irreducible polynomials good. They number \((h-1)/2\) for \(h\) odd and \(h/2\) for \(h\) even. Indeed pair each element of the norm-one group of order \(h+1\) with its inverse, omitting elements of square one.

Adjoin the residues \(\pm2\) to the good set to obtain \(U_0\). For each integral \(z\), the intersection \(U_0\cap(\bar z-U_0)\) has size at least \(2|U_0|-h\), which is three in odd characteristic and two in even characteristic. Since at most two, respectively one, of these choices are not good, we can take a good first summand. When the other is the reduction of \(\pm2\), lift it to \(\pm2+\delta\) with \(v(\delta)>v(4)\) odd, using the normalized valuation. Its discriminant has odd valuation \(v(\delta)+v(4)\). The complementary summand still has good reduction. This gives a pair of irreducible polynomials over \(F\). Irreducibility is open here by local constancy of nonzero square classes.

Over a number field use weak approximation on the first trace at the ramified places, avoiding the finitely many values giving either discriminant zero. Both quadratic fields then embed if \(D\) is division. For split \(D\) the matrix argument suffices.
\end{proof}

\subsection{Encoding several integral quantities by one norm}

Let \(a,b,c,t\in F\) with \(A=1+4a\ne0\) and \(bc\ne0\). In \(H=(A,b)\) put
\begin{align}
 h&=(1+I)/2,\qquad f=a^2/A-4,\qquad
 \xi=f h+tI+(1+c/b)J,\nonumber\\
 z(a,b,t)&=\Nrd(\xi)=-a f^2-A t(f+t)-b(1+c/b)^2 .
 \label{norm}
\end{align}
Thus \(h^2-h=a\) and \(\Trd(\xi)=f\). The variable \(t\) will let the same norm impose an extra condition at a selected place.

\begin{lemma}\label{compression}
Suppose \(F\) has characteristic zero and is complete for a normalized discrete valuation \(v\). Assume \(v(c)\ge0\) and \(H\) is division. The norm \(z(a,b,t)\) is integral if and only if
\begin{equation}\label{bounds}
 v(a)\ge0,\qquad v(A)=0,\qquad 0\le v(b)\le 2v(c),
 \qquad v(t)\ge0 .
\end{equation}
If the residue field is finite, these conditions force \(v(b)\) odd. In particular \(z(a,b,t)\in T(H)\) implies \eqref{bounds}. Over \(\mathbb R\), if \(z(a,b,t)\in T(H)\) then \(H\) splits.
\end{lemma}
\begin{proof}
In a division algebra over \(F\), an element of integral reduced norm has integral reduced trace. Indeed, if an element \(\xi_0\) of integral norm had trace \(u\) of negative valuation, the reduced characteristic polynomial of \(\xi_0/u\) would be \(Z^2-Z+\Nrd(\xi_0)/u^2\). It reduces to \(Z^2-Z\). Hensel's lemma would give two distinct roots over \(F\), impossible in a division algebra. This applies also to traces of norm-one elements, without any assumption on the residue field.

Suppose \(z(a,b,t)\) is integral. Thus \(f\) is integral. If \(v(a)<0\), then \(v(A)\ge v(a)>2v(a)\), which is impossible. Now \(v(A)>0\) would force \(a\) to be a unit and again make \(f\) nonintegral. Hence \(A\) is a unit. The polynomial \(Z^2-Z-a\) has unit discriminant and cannot split over \(F\). It defines an unramified quadratic field, also in residue characteristic two. Write \(E/F\) for this field. When the residue field is finite, its norm group consists of the elements of even valuation, so division forces \(v(b)\) odd.

The boundary divisors considered in Section~\ref{brsec} have infinite residue fields. We therefore prove the remaining bounds without using parity. Write \(x=fh+tI\in E\) and \(y=1+c/b\). In
\[
                   z=N_{E/F}(x)-b y^2
\]
neither term can have negative valuation. Otherwise the two terms must have the same negative valuation, and \(N_{E/F}(x)/(by^2)\) is a principal unit. Every principal unit is a norm from \(E\). Indeed choose \(u_0\in\OO_E\) with unit trace using surjectivity of the trace on the separable residue extension. For any principal unit \(\rho\), the polynomial
\[
 N_{E/F}(1+u_0 Z)-\rho
 =1-\rho+\operatorname{Tr}_{E/F}(u_0) Z+N_{E/F}(u_0) Z^2
\]
has a simple root modulo the maximal ideal at zero. Hensel's lemma gives a norm representation of \(\rho\). Applying this to the ratio above would make \(b\) a norm, contradicting division.

It follows that \(x\) is integral. Since \(fh\) is integral and \(I^2=A\) is a unit, \(t\) is integral. Also \(by^2=b+2c+c^2/b\) is integral. If \(v(b)<0\) or \(v(b)>2v(c)\), this expression has a unique term of negative valuation. Conversely the bounds imply integrality directly.
 
Over the reals, division forces \(A<0\) and \(f<-4\), so the Hamilton norm is at least \(f^2/4>4\). Two norm-one traces have sum at most four.
\end{proof}

\section{Equations for the varieties}\label{eqsec}

Fix \(p,r,S\) as in Theorem~\ref{law}. Write \(N=|\kappa(p)|\) and \(g(X)=X^N-X\). Choose a nondyadic place \(q\ne p\) with \((|\kappa(q)|-1)/2>N\). Let \(B\) be the quaternion algebra ramified exactly at \(p,q\). Choose \(c,\pi,\lambda\in k^\times\) such that
\begin{equation}\label{constants}
 (c)=(\mathfrak p\mathfrak q)^m,\quad
 v_p(\pi)=1,\quad v_q(\pi)=0,\quad
 v_p(\lambda)>6v_p(2)+1,\quad v_q(\lambda)<0 ,
\end{equation}
where \(\mathfrak p,\mathfrak q\) denote the corresponding prime ideals. Some \(m>0\) works by finiteness of the ideal class group. The remaining choices follow by weak approximation.

\subsection{Two symbols with one common entry}

The role of the two places is different. At \(p\) we want to choose the bits of the evaluation vector and reject the vectors outside \(S\). At \(q\) we require every bit to be zero, even after local extension. The fixed algebra \(B\) couples the two tests. The following table summarizes the variables used for one bit. Each membership in \(T\) contributes a free trace and two affine quadric surfaces. A membership in \(S_D\) contributes only one such surface.

\begin{center}
\small
\begin{tabular}{@{}p{.24\linewidth}p{.60\linewidth}r@{}}
\toprule
Data & Purpose & Dimension\\
\midrule
\(I_i,b_i\) & Choose the common first entry and the second entry & \(4\)\\
\(z_i\in T(H_i)\) & Control ramification and, in the smaller model, impose the last integrality condition & \(5\)\\
\(s_i\in S_{H_i^*}\) & Force \(H_i^*\) to split above \(q\) & \(2\)\\
\bottomrule
\end{tabular}
\end{center}

The pure quaternions of \(B\) form a three-dimensional space \(B^0\) with nondegenerate square form \(I\mapsto I^2\). Its associated pairing is \(\langle I,J\rangle=(IJ+JI)/2\). Fix \(J_0\in B^0\) of nonzero square. For each \(1\le i\le r\) take variable coordinates \((I_i,b_i)\) on \(B^0\times\mathbb G_m\), independently for the different indices. Put
\begin{align*}
 A_i&=I_i^2,\qquad a_i=(A_i-1)/4,\qquad
 B_i=\left(J_0-\frac{\langle J_0,I_i\rangle}{A_i}I_i\right)^2,\\
 H_i&=(A_i,b_i),\qquad H_i^*=(A_i,b_iB_i).
\end{align*}
Work where \(A_i a_i B_i b_i\ne0\). The projection of \(J_0\) anticommutes with \(I_i\) and has nonzero square. Thus these two elements generate \(B\), giving \(B\simeq(A_i,B_i)\). In the Brauer group we have
\begin{equation}\label{shift}
               [H_i^*]=[H_i]+[B].
\end{equation}
We will take \(\beta_i=[H_i^*]\) generically. At places where \(B\) is division, one of \(H_i,H_i^*\) has invariant zero and the other has invariant \(1/2\).

For every \(i\), impose
\begin{equation}\label{basic}
       z(a_i,b_i,t_i)\in T(H_i),\qquad
       s_i=2+1/a_i+\lambda\in S_{H_i^*}.
\end{equation}
Here \(z_i=z(a_i,b_i,t_i)\) is the norm in \eqref{norm}. The second uses just one trace with a fixed value. Two choices of the \(t_i\) and further equations will be used.

\hd{Arbitrary \(S\)}
Put all \(t_i=0\). For each excluded vector \(\epsilon\in G\setminus S\) take a separate row of variables \(x_{i\epsilon}\). Require
\begin{equation}\label{row}
 \begin{gathered}
 x_{i\epsilon}\in T(D_{i\epsilon}),\qquad
 D_{i\epsilon}=
 \begin{cases}
 H_i & \epsilon_i=0,\\
 H_i^* & \epsilon_i=1,
 \end{cases}\\
 F_\epsilon=\sum_i g(x_{i\epsilon})\ne0,\qquad
                   \pi/F_\epsilon^2\in T(B).
 \end{gathered}
\end{equation}
Over \(k_p\), if the evaluation vector were exactly \(\epsilon\), then every \(D_{i\epsilon}\) would be division. All the entries would be integral, so \(F_\epsilon\) would vanish modulo \(\mathfrak p\). But \(v_p(\pi/F_\epsilon^2)\le-1\), contradicting the last test by Lemma~\ref{trace}.

\hd{The smaller construction for \(S=G\setminus\{0\}\)}
Omit all rows \eqref{row}. Use just \eqref{basic}, with
\begin{equation}\label{short}
 F=g(a_1)+\pi\sum_{i=2}^r g(a_i)\ne0,\qquad
 t_1=\pi/F^2,\qquad t_i=0\quad(i>1).
\end{equation}
Over \(k_p\) the zero vector would force all \(H_i\) to be division. Lemma~\ref{compression} then makes all \(a_i\) and \(t_1\) integral, again impossible. The coefficient \(\pi\) ensures that in a larger residue field only \(a_1\) needs to give a nonzero residue of \(F\).

\subsection{The parameter space and compactification}

For each membership \(z\in T(D)\) use a fresh coordinate \(s\) on the base and put two copies of \eqref{quad} above it, for traces \(s,z-s\). Each prescribed single trace uses one copy of \eqref{quad}. Use any fixed symbol for the constant algebra \(B\). Invert all denominators, all specified nonzero quantities and the discriminants of all traces. This defines an affine variety \(V\) over a principal open in affine space. The open is nonempty. In particular \(B_i\) is not identically zero, as is seen by taking \(I_i\) perpendicular to \(J_0\) of nonzero square. Every free trace occurs in two nonconstant linear expressions, and \(s_i\) in \eqref{basic} is nonconstant.

Each affine quadric is smooth and geometrically integral of dimension two. The projection of \(V\) to the parameter open is smooth and surjective with geometrically integral fibers. Thus \(V\) is smooth and geometrically integral. Indeed after extension to an algebraic closure every component dominates the base by openness of smooth maps, and the generic fiber is integral. For each \(i\) the four coordinates of \(I_i,b_i\), one free trace and three quadrics contribute \(11\) dimensions. Each excluded row in \eqref{row} adds \(r\) variables and \(r+1\) sums of two traces, hence \(r+5(r+1)\) dimensions. In \eqref{short}, \(t_1\) is a rational function of the existing coordinates, so there are no additional dimensions.

Let \(X\) be a smooth projective compactification of \(V\), obtained by resolving a projective closure away from \(V\) in characteristic zero \cite{Hironaka}. Over \(\ol k\) make the dominant substitution \(b_i=u_i^2\) for every \(i\). The new parameter space is rational, and all the quaternion algebras split over its function field by \eqref{shift}. The companion matrices give rational points on the generic trace quadrics, which are therefore rational by projection. The product has geometrically integral generic fiber, so its function field over the new base is a purely transcendental extension. This exhibits a dominant rational map from a rational variety to \(X_{\ol k}\). In particular \(X\) is geometrically unirational.

\section{The Brauer group on the compactification}\label{brsec}

We prove Theorem~\ref{law}(i) for both constructions. There are two issues. The symbols must extend across every boundary divisor, and classes arising from the auxiliary quadrics must be accounted for. We use purity, residue functoriality, the Picard--Brauer sequence and the one-variable residue sequence as in \cite[\S\S1.5, 3.7, 4.3 and 6.2]{CTS} and \cite{GS}.

\begin{lemma}\label{extend}
Each \([H_i]\) extends to a class \(\alpha_i\in\Br(X)[2]\). Consequently \(\beta_i=\alpha_i+[B]\) extends the symbol \([H_i^*]\).
\end{lemma}
\begin{proof}
Pass to the completion at any prime divisor on \(X\). Its valuation is trivial on \(k\). If \(H_i\) splits there, the residue is zero. Otherwise the two norm-one elements witnessing \(z_i\in T(H_i)\) have integral traces in the completion. Lemma~\ref{compression} shows that \(A_i\) and \(b_i\) are units, since \(v(c)=0\). Their symbol again has zero residue. Completion preserves the residue field and has ramification index one. Purity gives the extension and injectivity into the function field preserves its order bound. On \(V\) the classes are given by their displayed unit symbols. This last assertion follows by injectivity for \(V\) as well.
\end{proof}

\begin{lemma}\label{generic}
Let \(K/k\) be any field extension. Let \(R\) be the polynomial ring over \(K\) in the base coordinates of Section~\ref{eqsec}, including the free traces, and let \(E=\operatorname{Frac}(R)\). If \(Q/E\) is the product of the projective closures of the generic trace quadrics, then
\[
   E(Q)=K(X),\qquad \Br(E)\xrightarrow{\;\sim\;}\Br(Q)
                         \hookrightarrow\Br(K(X)).
\]
Every class in \(\Br(X_K)\) comes from a unique class in \(\Br(E)\) in this diagram.
\end{lemma}
\begin{proof}
The projective closure of \eqref{quad} has discriminant \(s^2-4\) modulo squares. For a free trace or its complement this has two simple zeros in the free variable. For the fixed trace in \eqref{basic} the discriminant is
\begin{equation}\label{delta}
             s_i^2-4=\frac{(1+\lambda a_i)(1+(\lambda+4)a_i)}{a_i^2}.
\end{equation}
For \(\mu=\lambda,\lambda+4\), the polynomial \(4(1+\mu a_i)=\mu A_i+4-\mu\) is geometrically irreducible. Its homogeneous quadratic part has rank three, whereas the product of two linear forms has rank at most two. The two factors are nonassociate and neither is a multiple of \(a_i\), since \(\lambda\ne0,4,-4\). Thus all discriminants are nonsquares even after extending the constants to \(\ol K\).

On each quadric surface the two geometric rulings are exchanged by the discriminant character \cite[Proposition~6.2.3]{CTS}. The geometric Picard group of the product is the direct sum of the groups on the factors, as the geometric product is a product of projective lines. It is a permutation module with vanishing first Galois cohomology. Its invariants are generated by the factor hyperplane classes, all defined over \(E\). The geometric Brauer group of \(Q\) vanishes by rationality. Writing \(\Gamma_E\) for the absolute Galois group and \(\ol Q=Q_{\ol E}\), the relevant part of Hochschild--Serre is
\[
 \operatorname{Pic}(Q)\longrightarrow\operatorname{Pic}(\ol Q)^{\Gamma_E}
 \longrightarrow\Br(E)\longrightarrow\Br(Q)
 \longrightarrow H^1(E,\operatorname{Pic}(\ol Q)).
\]
The first map is surjective and the last group vanishes. This argument does not require independence of the discriminant characters. The equality of function fields follows from the construction. Finally a class on the proper \(X_K\) is unramified at every divisor of \(Q\) by the valuative criterion. Purity on \(Q\) and injectivity into its function field give the last assertion.
\end{proof}

\begin{proposition}\label{basis}
The images of the \(\beta_i\) are a basis of \(\Br(X_K)/\Br_0(X_K)\) for every \(K/k\), and they remain independent over \(\ol K\).
\end{proposition}
\begin{proof}
For a class on \(X_K\) let \(\eta\in\Br(E)\) be its representative from Lemma~\ref{generic}. We first constrain each residue of \(\eta\) at a height-one prime of \(R\).

\hd{A local comparison}
Complete at the prime, allowing also a finite unramified extension of the complete field. Suppose every quaternion algebra used for a trace now has a presentation by two units. A change of presentation acts linearly on the pure quaternions and preserves their square form. For each projective trace equation separately, rescale the homogenizing coordinate so that the coefficient \(s^2-4\) has valuation zero or one. Reduction of the resulting quadric has rank at least three. It is geometrically integral and generically smooth. These hypersurface models are flat over the valuation ring, since their defining forms are primitive. Their product is flat with geometrically integral and generically smooth special fiber.

Write \(\kappa\) for the original residue field and \(\kappa'\) for the residue field after the optional unramified extension. At the generic point of the special fiber the model is smooth over the new valuation ring. Its local ring is a discrete valuation ring, and the base uniformizer generates the maximal ideal. Write \(\kappa''\) for the residue field of this discrete valuation ring. It is a regular extension of \(\kappa'\). For the resulting complete field \(E'\), geometric integrality of \(Q\) gives an embedding \(K(X)=E(Q)\hookrightarrow E'(Q_{E'})\). Thus the generic point of the model maps to \(X_K\). Properness extends this map over the discrete valuation ring, so the class pulled back from \(\eta\) has zero residue there. Functoriality of residues, with ramification index one, gives
\[
 0=\operatorname{res}_{\kappa''/\kappa'}\operatorname{res}_{\kappa'/\kappa}
                 (\partial\eta)\quad\text{in } H^1(\kappa'',\Q/\Z).
\]
Since \(\kappa''/\kappa'\) is regular, the outer restriction is injective. Thus \(\operatorname{res}_{\kappa'/\kappa}(\partial\eta)=0\). Only the initial unramified extension, if any, can kill a nonzero residue.

\hd{Primes away from \(A_i b_i=0\)}
Here every \(H_i\) and \(B\) has a unit presentation. For \(H_i^*\) the rational function \(B_i\) may have a zero or a pole. If the residue of \(A_i\) is square, Hensel's lemma splits both symbols with that entry. Otherwise the constant class \(B=(A_i,B_i)\) has zero residue, forcing the valuation of \(B_i\) to be even by the symbol residue formula. Rescaling it by a square gives a unit. The local comparison therefore kills the residue of \(\eta\) without extension. It covers all trace degenerations, including those in \eqref{delta}.

\hd{The remaining primes}
The \(A_i\) are geometrically irreducible ternary forms, and the \(b_i\) are distinct variables. At \(A_i=0\) adjoin \(\sqrt{b_i}\) to the completed field. At \(b_i=0\) adjoin \(\sqrt{A_i}\). In the first case \(b_i\) remains a free variable on \(A_i=0\). In the second, \(A_i\) remains an irreducible polynomial on \(b_i=0\), so is nonsquare there. Thus each extension is unramified quadratic. It splits \(H_i\), while \(H_i^*\) becomes isomorphic to the constant algebra \(B\) by \eqref{shift}, since the two algebras have the same degree and class. The other coordinates have unit presentations as above. By the comparison, the residue of \(\eta\) is killed by the corresponding quadratic residue extension. The kernel of restriction on \(H^1(-,\Q/\Z)\) for a quadratic extension consists of the two characters factoring through its Galois group. Writing \(\chi_u\) for the character defined by a nonsquare residue \(u\), we obtain
\begin{equation}\label{res}
       \partial_{A_i}\eta\in\{0,\chi_{b_i}\},\qquad
       \partial_{b_i}\eta\in\{0,\chi_{A_i}\}.
\end{equation}

\hd{Removing the residues}
Subtract a sum of the \([H_i]\) to cancel the residues at all \(b_i=0\). Call the new class \(\eta'\). The alternatives in \eqref{res} at \(A_i=0\) are unchanged as sets. Fix \(i\), and let \(E_i\) be the field of the other variables. Every finite prime of \(E_i(b_i)\) comes from a height-one prime of \(R\) by Gauss's lemma. None is an \(A_j\)-prime, and all its residues for \(\eta'\) vanish. The affine-line Faddeev sequence \cite[Proposition~1.5.1]{CTS} gives \(\eta'\in\im(\Br(E_i)\to\Br(E))\). Its residue at \(A_i=0\) must therefore be pulled back from the residue field omitting \(b_i\). The character \(\chi_{b_i}\) cannot be pulled back, since it ramifies at \(b_i=0\) on that residue field with \(b_i\) adjoined. Thus the residue is zero for each \(i\).

Purity and homotopy invariance on \(\Spec R\) now give \(\eta'\in\im\Br(K)\). The nonzero residues of the individual \([H_i]\) at their own \(b_i=0\) prove independence modulo constants in \(\Br(E)\), even for algebraically closed \(K\). The injection in Lemma~\ref{generic} preserves that independence. Replacing \([H_i]\) by \(\beta_i\) only adds a constant. In fact \(\Br(K)\to\Br(E)\) is injective by pure transcendence, so we have a direct sum
\[
 \Br(X_K)=\Br(K)\ \oplus\ \bigoplus_{i=1}^r\F_2\beta_{i,K}.
\]
The same calculation over \(\ol K\) proves Theorem~\ref{law}(i).
\end{proof}

\section{Local images and simultaneous approximation}\label{local}

We prove \eqref{images} on the affine open \(V\). At a place \(w\) of any finite extension over \(v\), or directly over a finite extension \(M/k_v\), write \(n=[M:k_v]\). At finite places use the normalized valuation \(v_w\) and let \(e,f_w\) be the ramification index and residue degree, so \(n=ef_w\).

\subsection{Which symbols can be division?}

At every finite division place of \(H_i\), Lemma~\ref{compression} forces \(0\le v_w(b_i)\le2v_w(c)\) with \(v_w(b_i)\) odd. Thus \(v=p\) or \(q\). Division is impossible at real places by the same lemma. Away from \(p,q\) the class of \(H_i^*\) is consequently zero. Above \(q\), if \(H_i^*\) were division, \(A_i\) would be nonsquare. Since \(q\) is nondyadic this would imply \(v_w(a_i)\le0\) by Hensel's lemma. Then the prescribed trace \(2+1/a_i+\lambda\) would have a pole, which is impossible. Thus over \(q\) every \(H_i^*\) splits and \(H_i\) has the class of \(B\).

Here are choices realizing these requirements away from \(p\). Off \(p,q\), take \(b_i=1\) and general \(I_i\), so that every algebra splits. At \(q\), choose \(a_i\) integral with \(Z^2-Z-a_i\) irreducible modulo \(w\). The unramified quadratic field embeds in \(B_M\) whether \(B_M\) is split or division. If \(h\) is the image of a root, then \(I_i=2h-1\) is pure with square \(A_i=1+4a_i\). Choose \(b_i\) a uniformizer if \(B_M\) is division and \(1\) otherwise. Then \(H_i^*\) splits. The bounds on \(a_i,A_i,b_i\) hold.
For \eqref{row} take one integral variable in each row with \(g(x_{i\epsilon})\) a unit and the others zero. This makes each \(F_\epsilon\) a unit and is possible since the residue field has more than \(N\) elements. For \eqref{short} choose \(a_2,\ldots,a_r\) first. There are more than \(N\) admissible residues for \(a_1\), since the map \(u\mapsto u^2-u\) on a finite field of odd order \(h\) has image of size \((h+1)/2\). At most \(N\) residues annihilate \(F\), so \(t_1\) can be taken integral.

In these choices and below, the required square classes and valuation conditions persist on open neighborhoods. We may perturb the pure quaternions and other parameters there to avoid any excluded hypersurfaces, since a nonempty open set in a local affine space is Zariski dense. For the trace conditions, a target in \(T(D)\) is unrestricted when \(D\) splits, and integrality suffices at finite division places by Lemma~\ref{trace}.

\subsection{The prescribed trace at the marked place}

To obtain an ordinary choice of first entry above \(p\), take \(a\) integral with \(Z^2-Z-a\) irreducible modulo \(w\). Then \(a\) is a unit and \(A=1+4a\) is a nonsquare unit defining the unramified quadratic field, even at a dyadic place. Choose \(I_i^2=A\) as at \(q\). Taking \(b_i\) a uniformizer or \(1\) realizes either invariant of \(H_i\), hence either bit for \(H_i^*\). In the smaller construction we will also use one choice with a pole.

\begin{lemma}\label{fixed}
For either an ordinary choice or the choice \(A=\pi^{-1}\), \(a=(A-1)/4\), the prescribed trace \(s=2+1/a+\lambda\) satisfies \(s^2-4\in A M^{\times 2}\). Both choices are realized by pure quaternions. Thus \(s\in S_{H_i^*}\) whenever \(H_i^*\) is defined with this first entry.
\end{lemma}
\begin{proof}
Put \(d_2=v_w(2)\), \(s_0=2+1/a\). We have
\[
 s_0^2-4=A/a^2,\qquad
 \frac{s^2-4}{s_0^2-4}=1+\frac{\lambda(2s_0+\lambda)}{s_0^2-4}.
\]
For the ordinary entry \(s_0\) is integral and \(A/a^2\) is a unit. For the pole entry \(v_w(a)=-e-2d_2\), \(v_w(s_0)=d_2\) and \(v_w(A/a^2)=e+4d_2\). In both cases \(v_w(\lambda)>6d_2+e\) by \eqref{constants}. The fraction added to \(1\) has valuation greater than \(2d_2\). Thus the ratio is a square by Hensel's lemma. The discriminant is nonzero and has square class \(A\). It gives an admissible trace since \(H_i^*\) has first entry \(A\).

For the pole choice, if \(B_M\) is division then \(n\) is odd, so \(e\) is odd and \(\pi^{-1}\) is nonsquare. Its quadratic field embeds in \(B_M\). If \(B_M\) splits then any \(A\in M^\times\) occurs as the square of a trace-zero matrix, for instance one with rows \((0,A)\) and \((1,0)\). This justifies the initial choice of \(I_i\). At this point we need not yet have \(B_i\ne0\). The valuation conditions on \(A_i\) and the square classes of \(A_i\) and \((s_i^2-4)/A_i\) used in the argument are open and independent of \(B_i\). In particular the pole choice only needs \(v_w(a_i)=-e-2d_2\) and the indicated square classes. Perturbing inside these neighborhoods, and retaining the valuation conditions on \(F\) below, avoids the hypersurface \(B_i=0\).
\end{proof}

\subsection{Attaining and excluding evaluation vectors}

Fix a proposed vector \(\sigma\in G\) of invariants of the \(H_i^*\). By \eqref{shift}, the bits for \(H_i\) are \(\sigma_i+(n\bmod 2)\). The exclusions at \(n=1\) were proved just after \eqref{row} and \eqref{short}. We now realize every other case.

\hd{Arbitrary \(S\)}
Use ordinary first entries. When \(B_M\) splits, choose integral entries \(x_{i\epsilon}\) with \(F_\epsilon\ne0\). There is no integrality restriction on \(\pi/F_\epsilon^2\). When \(B_M\) is division and \(\epsilon\ne\sigma\), some \(D_{i\epsilon}\) splits. Give its entry a pole, keeping all others integral. Then \(F_\epsilon\) has a pole. If \(\epsilon=\sigma\), we are in the case \(n>1\). For \(f_w>1\) choose the first variable of the row with residue outside \(\kappa(p)\) and the rest zero. Then \(F_\epsilon\) is a unit. For \(f_w=1\) take one uniformizer and the rest zero. Now \(v_w(F_\epsilon)=1\) and \(v_w(\pi/F_\epsilon^2)=e-2\ge0\). All rows use independent variables.

\hd{The smaller construction}
If some \(H_j\) must split, use the pole entry of Lemma~\ref{fixed} with \(b_j=1\) at one such coordinate and ordinary choices elsewhere. Then \(v_w(g(a_j))=-N(e+2d_2)\). Even if multiplied by \(\pi\), this term has negative valuation, so \(F\) has a pole and \(t_1\) is integral. There is no integrality requirement on \(a_j\) in the split algebra.

It remains to consider all \(H_i\) division. For \(n=1\) this is exactly the excluded zero vector. Suppose \(n>1\) and use ordinary choices at all coordinates. When \(f_w>1\), we can choose a residue of \(a_1\) outside \(\kappa(p)\) for which \(Z^2-Z-a_1\) is irreducible. If \(f_w\) is even, every quadratic polynomial over the smaller field splits over the larger one, so all admissible residues lie outside. If \(f_w\) is odd and greater than one, there are at least \((N^{f_w}-1)/2>N\) admissible residues, by counting the image of \(u^2-u\) (of size half the field in characteristic two). This makes \(F\) a unit. Finally if \(f_w=1\), vary a lift of \(a_1\) modulo the square of the maximal ideal. Since \(g'(a_1)\equiv-1\) in the residue field, we can arrange \(v_w(F)=1\). Since \(f_w=1\) and \(n>1\) here, \(v_w(t_1)=e-2\ge0\). This proves attainability by Lemmas~\ref{trace}, \ref{compression} and \ref{fixed}.

The open \(V(M)\) is dense in \(X(M)\) by smoothness and the local implicit function theorem. Brauer evaluations are locally constant \cite{CTS,Viray}. Hence passing to the boundary adds no values and \eqref{images} follows. All local spaces are nonempty. Properness gives the full product of local spaces as adelic space, so adding these images proves \eqref{adel}.

\subsection{Lifting an adelic point with zero sum}\label{lift}

\begin{proof}[Proof of \eqref{approx} and completion of Theorem~\ref{law}]
By Lemma~\ref{extend}, reciprocity and continuity,
\[
 \ol{V(L)}\ \subseteq\ \ol{X(L)}
 \ \subseteq\ X(\A_L)^{\Br}
 \ \subseteq\ (e_L^{\rm ad})^{-1}(0),
\]
where the closures are taken in \(X(\A_L)\). We prove the reverse inclusion directly, using just the displayed classes. Fix a point of this zero set and finitely many local neighborhoods. Enlarge the set \(T\) of places where approximation is requested to include the archimedean places and all places over \(p,q\). Move the chosen local points into \(V\) inside their neighborhoods without changing any of the \(r\) evaluations. Shrink the parameter neighborhoods on \(T\) in advance. Require all nonvanishing conditions, the square classes of the symbol entries and the square classes of the nonzero trace discriminants to persist. The map to the parameter open is smooth at the chosen points. The local implicit function theorem thus allows us to shrink again so that every nearby parameter has local solutions in the original neighborhoods, including at the real places.

\hd{Fixing the global algebras}
For each \(i\), prescribe the local class of \(H_i\) at our chosen points on \(T\) and zero outside \(T\). Their invariants sum to zero by \eqref{shift}, the hypothesis on the adelic point and reciprocity for \(B\), which splits outside \(T\). Thus there exists a quaternion algebra \(C_i/L\) with exactly these local classes. We construct global parameters for which \(H_i\simeq C_i\). Then \(H_i^*\) too will have exactly the required local classes, including at all places outside \(T\).

\hd{Approximating the entries}
Approximate the prescribed pure elements by \(I_i\in B_L^0\) so closely that all \(A_i=I_i^2\) retain their local square classes on \(T\). At every division place of \(C_i\) the corresponding \(A_i\) is nonsquare. Thus the quadratic \'etale algebra \(E_i=L[Z]/(Z^2-A_i)\) embeds in \(C_i\). Indeed if \(C_i\) is division the quadratic field splits it everywhere, and for a matrix algebra either type of quadratic algebra embeds. Write \(C_i=(A_i,b_i')\). For \(w\in T\) the ratio of the desired second entry to \(b_i'\) is a local norm from \(E_i\), by the equality of local classes and the chosen square classes of \(A_i\). Approximate local preimages of the ratios by one \(u_i\in E_i^\times\), using weak approximation also for a split algebra. Then \(b_i=b_i' N_{E_i/L}(u_i)\) lies in the requested neighborhoods and \((A_i,b_i)\simeq C_i\). Approximate the \(x_{i\epsilon}\), when present, and the free traces independently. All rational expressions are continuous on the parameter open.

\hd{Solving the trace equations}
Every algebra now appearing in a trace equation is split away from \(T\). For each single trace, prescribed or free or complementary, at every division place its polynomial was irreducible at the given local point and stays so under sufficiently close approximation. This includes the prescribed trace on \(H_i^*\), for which there is no free coordinate. Keep all discriminants nonzero. The global embedding criterion then gives a rational point on each affine quadric \eqref{quad}, with the matrix argument in the everywhere split case.

The neighborhoods chosen at the start give nearby local solutions for the final parameters. Each resulting smooth projective quadric with a point has weak approximation, since projection makes it rational and the rational open is locally dense. Approximate on these quadrics, staying inside the prescribed affine neighborhoods. This constructs a point of \(V(L)\) arbitrarily close to the specified local points.

If a rational point exists, start with its diagonal adele and vary one component at a finite place away from \(p,q\). The evaluation there is zero. One may choose an open neighborhood missing any given proper closed subset, since local points at a smooth point are Zariski dense. Approximation now gives Zariski density over \(L\).
\end{proof}

\section{A model over the rationals and the role of odd degrees}\label{small}

\subsection{An explicit affine open of dimension 22}

For Theorem~\ref{main} over \(\Q\) one may take
\[
 p=2,\qquad q=7,\qquad B=(-1,7),\qquad
 c=14,\qquad \pi=2,\qquad \lambda=256/7 .
\]
These constants satisfy \eqref{constants}. The algebra is split at infinity and at odd places other than \(7\). It is division at \(7\) by the unramified quadratic norm test and hence at \(2\) by reciprocity. With \(J_0\) the generator of square \(-1\), take
\[
 A_i=-X_i^2+7Y_i^2+7Z_i^2,\qquad
 B_i=-1-X_i^2/A_i,\qquad a_i=(A_i-1)/4\qquad (i=1,2).
\]
In the notation of \eqref{short},
\[
  F=a_1^2-a_1+2(a_2^2-a_2),\qquad t_1=2/F^2,\quad t_2=0 .
\]
Use \eqref{norm} for \(z_i=z(a_i,b_i,t_i)\). For each \(i\) take one free trace \(u_i\) and impose \eqref{quad} on three separate triples of coordinates, with respective data
\[
 (A_i,b_i,u_i),\qquad (A_i,b_i,z_i-u_i),\qquad
 (A_i,b_i B_i,2+1/a_i+256/7).
\]
Here a triple lists the first entry, second entry and trace in that order. Use the nonvanishing conditions of Section~\ref{eqsec}. There are \(28\) coordinates and six smooth quadric equations over the parameter open.

For a point over \(\Q(\iota)\), \(\iota^2=-1\), take for both indices
\[
 (X_i,Y_i,Z_i)=(0,8/7,-\iota/7),\qquad b_i=1,\qquad u_i=0 .
\]
Then \(A_i=9\), \(a_i=2\), \(B_i=-1\) and \(F=6\). The traces are \(0,z_i,547/14\), where \(z_1=-80525/324\) and \(z_2=-20273/81\). For any of these traces \(s\) and the corresponding second entry \(b'\), put \(D=(s^2-4)/b'\). The coordinates
\[
                   (U,V,W)=\left(0,\frac{D+1}{2},\frac{1-D}{6}\right)
\]
satisfy \eqref{quad} since \(V^2-9W^2=D\). Over \(\Q\) the local image at \(2\) omits zero and all other local images are zero. This last argument excludes points on the entire smooth compactification.

\subsection{The first odd degree at completely split places}\label{odd}

When \(p\) splits completely, Theorem~\ref{law} gives a point exactly when \(0\in dS\). For a nonzero singleton no odd \(d\) works. For \(S=\F_2^2\setminus\{0\}\), a zero sum of length three uses each vector once. We now bound the first odd degree, when it exists, for a general family of classes.

\begin{proposition}\label{oddprop}
Let \(Y/k\) be smooth and proper with adelic points. Let \(C\subseteq\Br(Y)/\Br_0(Y)\) be isomorphic to \(\F_2^r\). Choose lifts of a basis, and suppose their Brauer--Manin set over \(k\) is empty. There is a finite set of places \(T\) such that, among extensions split completely at \(T\), the restricted classes either obstruct in every odd degree or first cease to obstruct in an odd degree \(m\) with \(3\le m\le r+1\). The first alternative holds exactly when one element of \(C\) already obstructs over \(k\). In the second alternative they cease to obstruct in every odd degree at least \(m\). Each admissible \(m\) occurs, with actual rational points in the unobstructed cases.
\end{proposition}
\begin{proof}
Take \(T\) to contain all archimedean places and enough finite places that \(Y\) extends to a proper model and the finitely many lifts extend on it away from \(T\). Such a model and extensions exist by spreading out, using torsion and the Kummer sequence after inverting the orders \cite{CTS}. At unmarked places all evaluations remain zero over arbitrary finite local extensions, by properness and the trivial Brauer group of the ring of integers of a nonarchimedean local field.

At each place in \(T\), differences of evaluations of each lift are killed by two, since twice the lift is constant. Each global sum is itself killed by two by reciprocity for the constants. Thus the possible global vectors over \(k\) form a nonempty subset \(S_0\subseteq G\) missing zero. Over an extension of degree \(d\) split completely at \(T\) the image is \(dS_0\). Indeed the \(d\) copies of each marked place can be grouped into \(d\) independent sets of choices for the ground-field sum. Such extensions exist in every degree, by approximating monic polynomials with distinct split roots at \(T\) and an Eisenstein polynomial at an extra finite place.

An odd zero sum in \(S_0\) is impossible if some linear functional on \(G\) takes value one on every member of \(S_0\). Conversely, in the absence of odd zero sums the assignment \(s\mapsto1\) on \(S_0\) respects all linear relations, so extends to a linear functional on \(G\). By the coordinate pairing this is precisely the existence of a single obstructing class in \(C\). The argument uses only global sums. Local evaluations of the chosen lifts need not themselves have order dividing two.

If an odd zero sum exists, a shortest one has distinct terms, since repeated pairs can be deleted. No proper nonempty subsum vanishes. An odd one would be shorter, and an even one could be removed. Hence deleting one term leaves a linearly independent set, giving the bound \(r+1\). This is the elementary abelian \(2\)-group case of the Davenport bound \cite[Theorem~3.1]{GG}. Pairs of equal terms give every larger odd length. For any allowed \(m\), take \(S\) to consist of \(m-1\) independent vectors and their sum in \(G\). The full set is its only nonempty zero subsum of distinct terms. The ground-field images alone can already be realized by \cite[Theorem~7.1]{Berg}. Applying Theorem~\ref{law} gives actual points in each unobstructed case by \eqref{approx}.
\end{proof}

\begin{corollary}\label{rank}
A single class of order two modulo constants cannot explain the failure of the Hasse principle on a smooth proper variety with points over every proper finite extension. The rank in Theorem~\ref{main} is minimal for an obstruction by an elementary abelian \(2\)-group modulo constants.
\end{corollary}
\begin{proof}
For \(r=1\) the finite alternative in Proposition~\ref{oddprop} is impossible. This is the persistence argument of \cite[\S8]{BN} in the smooth projective geometrically integral case. A cubic extension of \(k\) split at \(T\) still has an obstruction from the restricted class.
\end{proof}

The sharpness in Corollary~\ref{rank} concerns elementary abelian \(2\)-groups. Index one alone does not exclude single-class obstructions. For example, Biswas, C~Ramachandran and Samanta \cite[Theorem~1.5]{BCRS} obtain index-one examples for odd prime torsion under a roots-of-unity hypothesis. Proposition~\ref{oddprop} controls only the given classes after restriction. For a general \(Y\), other classes or other obstructions may still prevent solubility.

\subsection{Which local points can be approximated?}\label{partwa}

For any \(L/k\) finite and any finite set \(T\) of places of \(L\), let \(P\) be the set of places above \(p\), and set
\[
 E_w=e_{L_w}(X(L_w)),\qquad
 \Sigma(U)=\sum_{w\in U}E_w\quad(U\subseteq P),\qquad
 \Sigma(\varnothing)=\{0\}.
\]
These are sums of sets, with one choice at each place. By \eqref{images} and \eqref{approx}, the closure of the diagonal image of \(X(L)\) in \(\prod_{w\in T} X(L_w)\) consists of the tuples satisfying
\begin{equation}\label{partial}
               \sum_{w\in T\cap P} e_{L_w}(x_w)\ \in\ \Sigma(P\setminus T).
\end{equation}
Indeed this condition is closed by local constancy and is necessary by reciprocity. If it holds, the remaining components can be filled in to give total zero, since every element of \(G\) is its own negative. Approximation gives the desired tuple in the closure. Thus arbitrary local points at \(T\) can be approximated simultaneously if and only if \(\Sigma(T\cap P)\subseteq\Sigma(P\setminus T)\).

\begin{corollary}\label{places}
For the variety of Theorem~\ref{main} constructed with \(r=2\), weak approximation fails over every proper finite extension \(L/k\), although \(X(L)\) is Zariski dense. Put \(h=|P|\), \(d=[L:k]>1\). The least number of places at which simultaneous approximation can fail is
\[
 \begin{cases}
 h-1 & \text{if }d\ge3\text{ and some }w\in P\text{ has local degree one},\\
 h   & \text{otherwise}.
 \end{cases}
\]
In particular, for this fixed \(X/k\) that least number is unbounded as \(L\) varies.
\end{corollary}
\begin{proof}
Here \(S=G\setminus\{0\}\) and \(S+S=G\). The total image \(\Sigma(P)\) is \(G\), so prescribing all \(h\) places can fail. Leaving either two places of \(P\) free or one place of local degree greater than one makes the right side of \eqref{partial} all of \(G\). If just one place of local degree one is free, its image is \(S\). For \(d\ge3\) the prescribed places above \(p\) then contribute \(G\), so their sum can be zero, which the remaining place cannot cancel. In the split quadratic case the prescribed place contributes only \(S\), and the remaining place can match it. Finally there are degree-\(d\) extensions splitting \(p\) completely for all \(d\), by the polynomial argument in Proposition~\ref{oddprop}.
\end{proof}

Suppose \(p\) splits completely. In degree three a pair above \(p\) obstructs approximation precisely for equal evaluations. In degree two it does so precisely for distinct evaluations.

\section{Finite exceptional sets and individual field tests}\label{down}

\begin{proof}[Proof of Theorem~\ref{finite}]
Extension of points proves (ii) implies (i), and (iii) implies (ii). Suppose (i) holds. Order extension classes by \(k\)-embedding. For each maximal \(K\) of \(\D\), take the variety \(X^{(K)}\) of Theorem~\ref{main} over \(K\), using the construction of Theorem~\ref{law}. Set
\begin{equation}\label{weil}
                    Z=\prod_{K\in\max\D}\Res_{K/k} X^{(K)} .
\end{equation}
Use \(\Spec k\) for the empty product. After passage to a separable closure the factors become products of conjugate varieties. Thus the result is smooth, geometrically integral and geometrically unirational. It is projective by descent of the external tensor product of the conjugate ample line bundles, with its natural permutation descent data. Its dimension is \(22\sum_{K\in\max\D}[K:k]\).

For each finite \(L/k\), write \(K\otimes_k L=\prod_j M_j\), with \(j\) depending on \(K,L\). Then
\[
                     Z(L)=\prod_{K,j} X^{(K)}(M_j).
\]
A factor field of degree one over \(K\) gives a \(k\)-embedding of \(L\) into \(K\) by restriction of the corresponding projection. Conversely every such embedding gives a \(K\)-algebra map to \(K\) and hence a factor of degree one. By Theorem~\ref{main}, emptiness is therefore equivalent to \(L\in\D\). The analogous product at a completion always has points.

We check the closure assertion, which also gives the density needed for (iii). Over \(L\) each factor is a restriction of scalars from some \(M=M_j\) of a variety \(W=X^{(K)}_M\). The canonical identification of adelic spaces is a homeomorphism
\[
                       Z(\A_L)\simeq\prod_{K,j}X^{(K)}(\A_{M_j}).
\]
Under this identification \(Z(\A_L)^{\Br}\) is contained in the product of the Brauer--Manin sets on the right. To see this, pull a class on \(W\) back along \(Z_M\to W\) by projection and the evaluation morphism, then take corestriction along \(Z_M\to Z_L\). Indeed if \(\gamma\in\Br(W)\) and \(\gamma'\in\Br(Z_L)\) is the resulting class, then at a place \(v\) of \(L\) we have
\[
 \operatorname{inv}_v(\gamma'(z_v))
     =\sum_{w\mid v}\operatorname{inv}_w(\gamma(x_w)),
\]
where \(x_w\) are the corresponding points of \(W\) over \(M_w\). The local invariant of a corestriction equals the original invariant \cite{GS,CTS}. In particular there is no local degree factor in this formula. The inclusion used here is \cite[(1.2) and Corollary~3.2]{CL}. For the general equality for Weil restrictions see Zhang \cite{Zhang}. Consequently
\[
 \ol{Z(L)}
 \ \subseteq\ Z(\A_L)^{\Br}
 \ \subseteq\ \prod_{K,j}X^{(K)}(\A_{M_j})^{\Br}
 \ =\ \prod_{K,j}\ol{X^{(K)}(M_j)}
 \ =\ \ol{Z(L)}.
\]
Here the middle equality uses \eqref{approx} over each \(M_j/K\).

If \(Z(L)\ne\varnothing\), choose a finite place of \(L\) avoiding the rational primes below all the marked places. At every place of every \(M_j\) above the chosen place, evaluation is zero for the basis classes. The product of the closures therefore permits arbitrary simultaneous variation at that completion, starting from a diagonal point. This gives local density on the restriction of scalars, hence Zariski density. Zariski density over \(M_j\) alone would not justify this step. Every infinite algebraic extension contains finite subextensions of unbounded degrees and so contains a finite extension outside \(\D\). Density persists under further extension.
\end{proof}

\begin{corollary}\label{necessary}
Fix a finite extension \(K/k\). There are two smooth projective geometrically integral, geometrically unirational varieties over \(k\) whose point-existence answers agree on every algebraic extension except the isomorphism class of \(K\). Both have points at every completion after every finite base change, and their indices after each such change are one.
\end{corollary}
\begin{proof}
Apply \eqref{weil} first to the set of all intermediate fields of \(K/k\) up to \(k\)-isomorphism and then to its subset of proper subfields of \(K\). The two lists are finite by passage to a finite Galois closure. They differ exactly at \(K\). After any finite base change there are points over all sufficiently large relative degrees. Since the index is the gcd of degrees of closed points, it divides every such degree and is one.
\end{proof}

\begin{example}
Take \(K=\Q(\sqrt2,\sqrt3)\). Its proper subfields are \(\Q\) and the three quadratic fields \(\Q(\sqrt2)\), \(\Q(\sqrt3)\) and \(\Q(\sqrt6)\). Using \(K\) alone in \eqref{weil} gives a variety of dimension \(88\) with these four exceptions and \(K\) itself. Taking the product of the restrictions from the three quadratic fields gives a variety of dimension \(132\) with just the four smaller exceptions. Thus their answers differ at \(K\) but agree at every other quartic field, as well as in every other degree.
\end{example}

\Needspace{12\baselineskip}
\begin{corollary}[Exact fields of definition]\label{primitive}
The variety \(Z\) in Theorem~\ref{finite} can also be chosen so that for every finite extension \(L/k\)
\[
 \ol{\{P\in Z(L): k(P)=L\}}= Z(\A_L)^{\Br}.
\]
Here \(k(P)\) is the residue field of the image of \(P\) on \(Z\), viewed inside \(L\). Thus the finite extensions generated by single points in the sense of Mazur and Rubin \cite[Definition~1.7]{MR} are precisely the extensions outside \(\D\).
\end{corollary}
\begin{proof}
If \(\D\) is empty take the projective line, which has weak approximation. Otherwise keep \eqref{weil}. In both cases \(Z\) has positive dimension. The inclusion from left to right follows from reciprocity. For the converse fix an adelic point on the right and finitely many neighborhoods. Choose a finite place \(v\) of \(k\) away from the places below the prescribed and the marked places. The proof above allows arbitrary simultaneous variation at all \(w\mid v\) in \(L\), preserving membership in the Brauer--Manin set.

The product of these local spaces is the space of \(k_v\)-points of \(R_L=\Res_{L/k} Z_L\). For each proper intermediate field \(k\subseteq E\subsetneq L\), the map \(\Res_{E/k} Z_E\to R_L\) is a closed immersion of smaller dimension. Indeed over \(\ol k\) it repeats coordinates along the fibers of restriction of embeddings. The finite union of these images cannot contain the local points of the smooth geometrically integral \(R_L\), since these are nonempty and Zariski dense. Choose local neighborhoods disjoint from the union. Approximation with these extra requirements gives a point which descends to no proper intermediate field.
\end{proof}

The distinction in Corollary~\ref{primitive} matters for general varieties. For example \(\Spec k\) and the projective line have points over the same extensions, but only the latter has closed points of degree greater than one.

Corollary~\ref{necessary} shows that omitting one finite extension prevents recovery of the full list of algebraic extensions admitting points. The finiteness hypothesis in Theorem~\ref{finite} matters. There are uncountably many upward closed collections of finite extensions, already by taking the upward closures of arbitrary sets of quadratic fields. Only countably many finite-type schemes exist up to isomorphism over a fixed number field. The least dimension of a smooth projective geometrically unirational example in Theorem~\ref{main} also remains undetermined.

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}